\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=24mm,bottom=25mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,xcolor,hyperref,fancyhdr}
\definecolor{ink}{HTML}{152D45}
\definecolor{petrol}{HTML}{006A65}
\hypersetup{colorlinks=true,linkcolor=petrol,citecolor=petrol,urlcolor=petrol}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\mathbf 1}
\newcommand{\cL}{\mathcal L}
\newcommand{\cK}{\mathcal K}
\newcommand{\cG}{\mathcal G}
\newcommand{\cT}{\mathcal T}

\begin{document}
{\fontsize{22}{26}\selectfont\color{ink}\sffamily\bfseries
Shared stabilizer dictionaries\\for entire energy bands\par}\vspace{3mm}{\color{petrol}\hrule height 1.15pt}\vspace{3mm}
\textbf{Abstract.}
A shared stabilizer dictionary approximates every vector in a spectral subspace using the same list of stabilizer states. For finite-range, translation-invariant quantum lattice interactions, we determine the fixed-error exponential list-size rate at any energy-density threshold below the maximum. It is the maximum of the finite-block regularized dictionary rate over translation-invariant states with energy density at or above the threshold. Strictly above this rate one list has exponentially small error in operator norm on the entire band; strictly below it every list misses some band vector almost entirely. We also give a uniform endpoint theorem under a zero-mean-entropy, common-formation-rate hypothesis. The same results hold for dictionaries of product vectors across a fixed partition into parties.

\textbf{Author.} requirebuzz.

\section{The cost of one shared list}
Take a site of $b$ qubits, $d=2^b$. A dictionary is a finite list of stabilizer vectors on the entire physical register. Alternatively split each site among a fixed number of parties and allow all product vectors across the parties, grouping all sites of each party. We work over $\mathbb C$. All logs are natural unless specified. Denote the span projector by $P_D$, its list size by $|D|$, and the least size spanning a given vector by $\chi$. In the second model $\chi$ is ordinary tensor rank. A site may itself be a finite block. We use suprema to allow nonclosed sets of product spans.

For a state $\rho$ put
\[
 a_n(R,\rho)=\sup_{|D|\le e^{nR}}\Tr P_D\rho^{\otimes n},\qquad
 K(\rho)=\inf\{R\ge0:a_n(R,\rho)\longrightarrow1\}.
\]
For any purification, projecting only its physical side gives exactly this squared overlap. In the product model this is the approximate tensor rank problem for the purification with a single extra party holding the reference. Indeed a vector in the span tensored with the reference is a sum of the dictionary vectors times reference vectors.

Write $\bar\eta=j^{-1}\sum_{i=1}^j\eta_i$ for a $j$-site state. Define $G$ by taking the lower boundary of the closure of the epigraph generated by
\begin{equation}\label{eq:def}
 \left(\bar\eta,\frac{\log |D|-S(\eta)}{j}\right),\qquad
 \operatorname{supp}\eta\subseteq\operatorname{ran}P_D,\quad j\ge1 .
\end{equation}

Here $S$ is von Neumann entropy. Define $L$ in the same way with pure $\eta$ and hence zero entropy. Allowing an ensemble of vectors with individual lists of equal maximum size in the definition of $L$ gives the same function by time sharing. Products and approximations of proportions show that both closed epigraphs are convex. In particular $0\le G\le L\le\log d$.

\begin{theorem}[Entropy correction and exponential threshold]\label{thm:K}
For every state, including singular states,
\[
 K(\rho)=S(\rho)+G(\rho),\qquad
 \max\{L(\rho),S(\rho)\}\le K(\rho)\le L(\rho)+S(\rho).
\]
At any $R<K(\rho)$ the captured mass is at most $e^{-cn}$, and at any $R>K(\rho)$ the missed mass is at most $e^{-cn}$ for all large $n$, with $c>0$. For every $j$-site state $\eta$,
\begin{equation}\label{eq:sandwich}
 G(\eta)\ge jG(\bar\eta),\qquad K(\eta)\le jK(\bar\eta).
\end{equation}
Consequently the entropy gain $jS(\bar\eta)-S(\eta)$ bounds both $G(\eta)-jG(\bar\eta)$ and $jK(\bar\eta)-K(\eta)$.
\end{theorem}

For example the maximally mixed state costs $\log d$ in this problem although its ensemble formation rate is zero. On pure states $K=L$. The two inequalities in \eqref{eq:sandwich} will be proved separately. They yield opposite spatial approximations to the same coding rate.

\subsection{Strong converse and continuity}
We start with an elementary small-error polynomial estimate. For $1\le l\le n/2$ there is a polynomial $p$ of degree $O(\sqrt{nl})$ with $p(0)=1$ and $|p(i)|\le e^{-l}$ on $1,\ldots,n$. Multiply $\prod_{j=1}^l(1-x/j)$ by the factors
\[
 \frac{T_{s_a}((n+a-2x)/(n-a))}{T_{s_a}((n+a)/(n-a))},
 \quad a=l,2l,4l,\ldots\le n/2,\qquad
 s_a=\lceil 5l\sqrt{n/a}\rceil ,
\]
where $T_s$ is a Chebyshev polynomial. Each factor has modulus at most one on $[0,n]$ and at most $2e^{-10l}$ on $[a,n]$ by $\operatorname{arcosh}((n+a)/(n-a))\ge2\sqrt{a/n}$. At an integer $i>l$, if $q$ factors are active then $q\ge1$, $i/l\le2^{q+1}$ and the initial product has modulus $\binom{i-1}l\le(ei/l)^l$. These bounds prove the claim, and the degree sum is geometric.

Let $x$ purify $\rho$ on a copy of the site. Suppose along some lengths a dictionary of size $\le e^{nR}$ captures mass $p_n=e^{-o(n)}$. Normalize the projection of $x^{\otimes n}$ onto its span times the reference. Apply the polynomial to $J=\sum_i(I-|x\rangle\langle x|)_i$ with $l=o(n)$ and $e^{-l}=o(\sqrt{p_n})$. The result, normalized, approaches $x^{\otimes n}$ in norm, since its perfect component has amplitude $\sqrt{p_n}$. Every term of degree at most $k$ acts on at most $k$ site pairs. Expanding just the physical factors in Paulis multiplies the required list size by at most
\[
 B(n,k)=\sum_{i\le k}\binom ni d^{2i}.
\]
The reference operators are unrestricted. This count works even for a sum of arbitrarily many such terms by grouping the physical Paulis. It is $e^{o(n)}$ for $k=o(n)$.

A single sufficiently good block suffices to cover all large lengths at arbitrarily small rate slack. Indeed decompose $x^{\otimes m}$ into its dictionary projection and the orthogonal error of squared norm $q$. On $N$ blocks retain at most $tN$ error positions, $q<t<1/2$. The discarded squared norm is exponentially small by the binomial tail. The list size is bounded by $|D|^N e^{Nh(t)}d^{mtN}$ with $h$ the binary entropy in nats. A remainder costs at most $d^m$. Choosing first $t$ small and then $m$ large proves $K(\rho)\le R$. The same expansion at every rate strictly above $K$ proves exponential accuracy there, uniformly on a neighborhood of each state by continuity of the original block success. These arguments give the two exponential assertions. They also give $K(\rho^{\otimes j})=j K(\rho)$ by taking multiples.

For continuity, purifications $x,y$ of states at trace distance $\epsilon$ can be chosen at vector distance $\le\sqrt{2\epsilon}$ with real nonnegative overlap. A plane rotation $U=I+E$ mapping $x$ to $y$ has $\|E\|\le\sqrt{2\epsilon}$. Apply $U^{\otimes n}$ to a good purification approximant, keeping at most $tn$ occurrences of $E$, $t=4e\sqrt{2\epsilon}<1/2$. The operator tail tends to zero by $\binom ni\|E\|^i\le(e\|E\|n/i)^i$. The list factor is at most $B(n,\lfloor tn\rfloor)$. Reversing the roles gives
\[
 |K(\rho)-K(\sigma)|\le h(t)+2t\log d .
\]
In particular a compact set of states with $K<R$ admits a single list of rate $R$ and uniform exponential accuracy on their powers, by a finite subcover and a finite union.

\subsection{Symmetrization at the entropy rate}
We record a localization argument using the symmetric purification familiar from postselection \cite{post}. For a state $\tau$ on $n$ sites write $\nu$ for its average over all site permutations. The vector $z=\operatorname{vec}\sqrt{\nu}$ is a symmetric purification on physical-reference pairs. With uniform probability $dx$ on unit rays of one pair and $D_n=\binom{n+d^2-1}{d^2-1}$ one has
\[
 z=D_n\int x^{\otimes n}\langle x^{\otimes n},z\rangle\,dx .
\]
This follows by unitary invariance and irreducibility on the symmetric space. Write $\rho_x$ for the physical marginal. For a Hermitian contraction $F$, let $\widehat F=n^{-1}\sum_iF_i$. If $\Tr F\rho_x\ge b+\delta$, then
\begin{equation}\label{eq:frame}
 |\langle x^{\otimes n},z\rangle|
 \le e^{-c_\delta n}+\sqrt{\Tr\tau\,\id_{[b,\infty)}(\widehat F)} .
\end{equation}
Indeed split at $b$, use Hoeffding on the product and permutation invariance of the spectral test. The reverse sign is allowed. Moreover the integral over \emph{all} rays with this inequality on $\Tr F\rho_x$, as an operator integrating the projectors with weight $D_n$, has norm at most one. On the low spectral subspace $\widehat F<b$ its norm as a map out of that subspace is $\le D_n e^{-c_\delta n}$. Thus the same estimate for the norm of the bad part of the synthesis holds with no polynomial loss on the square root term. This last observation applies also to disjoint measurable pieces of these sets.

\begin{lemma}\label{lem:twirl}
If $\nu_n$ is the symmetrization of $\eta^{\otimes N}$, for fixed $j$-site $\eta$, $n=jN$, $\theta=\bar\eta$, then
\[
 S(\nu_n)/n\longrightarrow S(\theta),\qquad
 D(\nu_n\Vert\theta^{\otimes n})=o(n).
\]
\end{lemma}
\begin{proof}
The empirical average of each fixed $F$ concentrates exponentially around $\Tr F\theta$ by independence of the $N$ blocks. Outside any neighborhood of $\theta$ a finite number of strict one-sided tests suffices by compactness. Thus \eqref{eq:frame} makes the corresponding synthesis exponentially small. On a small neighborhood we have $S(\rho_x)>S(\theta)-\delta/2$. For any projector $P$ of rank at most $e^{n(S(\theta)-\delta)}$,
$\Tr P\rho_x^{\otimes n}\le e^{-cn}$ uniformly there. In fact Schatten H\"older gives the bound
$\exp[\frac{a-1}{a}(\log\operatorname{rank}P-nS_a(\rho_x))]$ for $a>1$, with $S_a=(1-a)^{-1}\log\Tr\rho_x^a$. Take $a$ close to one by continuity near $\theta$, shrinking the neighborhood if needed. Applying $P$ to the physical side of the integral shows $\Tr P\nu_n\le e^{-c'n}$. Apply this to the spectral projector of eigenvalues above $e^{-n(S(\theta)-\delta)}$. This gives the entropy lower bound. Subadditivity gives the upper bound, and the relative entropy is exactly $nS(\theta)-S(\nu_n)$ since all one-site marginals are $\theta$. The zero-entropy case follows directly.
\end{proof}

In particular any test accepting $\theta^{\otimes n}$ except with exponentially small probability also accepts $\nu_n$ with probability tending to one by binary data processing. If the test has exponentially small acceptance on all rank-$e^{nR}$ ensembles and the same completeness in a neighborhood of $\theta$, then $L(\theta)\ge R$. Otherwise a finite witness of cost below $R$ in that neighborhood contradicts the lemma, since products and permutations preserve the rank bound.

\subsection{Proof of the formula}

A dictionary capturing asymptotically all of $\rho^{\otimes n}$ gives, by normalized projection, a state with entropy $nS(\rho)+o(n)$ by trace continuity of entropy, and average marginal tending to $\rho$. Its spectral decomposition witnesses $L(\rho)\le K(\rho)$, and \eqref{eq:def} gives $S(\rho)+G(\rho)\le K(\rho)$.

Conversely take a witness $\eta,D,j$ in \eqref{eq:def}, with $\theta=\bar\eta$. We compress the permutation average in Lemma~\ref{lem:twirl} to a small number of permuted lists. For fixed $\delta>0$ truncate $\eta^{\otimes N}$ spectrally to eigenvalues at most $e^{-N(S(\eta)-j\delta)}$, without renormalizing. The trace loss is exponentially small by the classical law of large numbers with exponential tails on the positive spectrum. Write $X$ for a uniform random permutation of this truncated state. Let $T$ be the spectral typical projector of $\theta^{\otimes n}$ of rank at most $e^{n(S(\theta)+\delta)}$ with exponentially small lost mass on $\nu_n$. For the latter assertion measure the support observable $-\log\theta$ on each physical site. The support is certain and the $N$ block sums are independent bounded variables of the correct mean, so Hoeffding applies also after symmetrizing.

For $M$ independent choices with average $Y$, Hilbert--Schmidt variance and Cauchy--Schwarz give
\[
 \mathbb E\|T(Y-\mathbb E X)T\|_1
 \le\sqrt{(\operatorname{rank}T)\mathbb E\Tr X^2/M}
 \le\sqrt{e^{n(S(\theta)-S(\eta)/j+2\delta)}/M}.
\]
Choose $M=\lceil e^{n(S(\theta)-S(\eta)/j+3\delta)}\rceil$. The expected loss on compressing $Y$ to $T$ is exponentially small in trace norm by the gentle measurement bound and Jensen, since $\mathbb E X\le\nu_n$. The same holds for $\mathbb E X$. Some $Y$ therefore approximates $\nu_n$ exponentially well and is supported on a union of $M$ dictionaries of size $|D|^N$ each. If $P$ projects onto their span, $\Tr P\nu_n\to1$. Binary data processing in Lemma~\ref{lem:twirl} implies $\Tr P\theta^{\otimes n}\ge e^{-o(n)}$. The strong converse just proved gives
\[
 K(\theta)\le S(\theta)+(\log |D|-S(\eta))/j+3\delta .
\]
Continuity and closure prove the formula. Flattening a witness on repeated $j$-site blocks proves $G(\eta)\ge jG(\bar\eta)$ directly. To prove the opposite inequality for $K$, choose a compact neighborhood of $\theta$ with a common list of rate $R>K(\theta)$ on $n$ sites. Apply its complementary projection to the frame integral in Lemma~\ref{lem:twirl}. The nearby inputs have exponentially small error, the other inputs have exponentially small amplitude. Thus the list captures $\nu_n$ exponentially well. Some permutation of that list captures $\eta^{\otimes N}$ at least as well. This gives $K(\eta)\le jK(\theta)$, completing Theorem~\ref{thm:K}.

\section{Quantum sources on a lattice}
Write $\Lambda_n=[1,n]^D\cap\mathbb Z^D$, $V_n=n^D$. For a translation-invariant state $\xi$ write $\xi_m$ for its restriction to $\Lambda_m$ and $s(\xi)$ for its mean entropy. Define
\[
 \cL(\xi)=\sup_m\frac{L(\xi_m)}{V_m},\quad
 \cG(\xi)=\sup_m\frac{G(\xi_m)}{V_m},\quad
 \cK(\xi)=\inf_m\frac{K(\xi_m)}{V_m}.
\]
All three extrema are limits as $m\to\infty$, and
\begin{equation}\label{eq:spatial}
 \cK=s+\cG,\qquad \cL\le\cK\le\cL+s .
\end{equation}
To see this, an extension $\omega_{AB}$ satisfies
\[
 K(AB)\le K(A)+\log d_B,\qquad
 G(A)\le G(AB)+2\log d_B,\qquad L(A)\le L(AB).
\]
The first follows by adding a full basis, the second by contracting each witness dictionary against a basis on the discarded registers and using $S(AB)-S(A)\le\log d_B$ per block. For the third, resolving the same contractions into an ensemble leaves the size bound on each individual vector unchanged. Use computational basis contractions in the stabilizer model and party-product basis contractions in the tensor model. Tiling by $m$-cubes and discarding a vanishing fraction now gives the limits by \eqref{eq:sandwich} and the identical flattening inequality for $L$. Entropy subadditivity gives $s=\inf_m S(\xi_m)/V_m$. Thus $\cK$ is upper semicontinuous and $\cL,\cG$ are lower semicontinuous in the topology of local convergence. In particular $\cL$ is continuous at every source of zero mean entropy.

\begin{theorem}[Ergodic compression and a universal list]\label{thm:erg}

For each $R\ge0$ there are lists $D_n$ of size at most $e^{RV_n}$ independent of the source. Every ergodic translation-invariant state $\xi$ satisfies
\[
 \begin{array}{ll}
 \cK(\xi)<R &\Longrightarrow\quad \Tr P_{D_n}\xi_n\longrightarrow1,\\
 \cK(\xi)>R &\Longrightarrow\quad \sup_{|D|\le e^{RV_n}}\Tr P_D\xi_n\longrightarrow0 .
 \end{array}
\]
If a source is a mixture of ergodic states with law $\pi$, the liminf and limsup of the optimal captured mass lie, respectively, above $\pi\{\cK<R\}$ and below $\pi\{\cK\le R\}$. Thus the fixed-mass cost is a quantile wherever the quantile is continuous.
\end{theorem}

\subsection{Local statistics and shared lists}
We give details that also yield exponential estimates for spectral subspaces. For a local Hermitian contraction $F$ on an $m$-cube let $A_n(F)$ be the sum of all translates fully contained in $\Lambda_n$, divided by $V_n$. For ergodic $\xi$ the variance of $A_n(F)$ tends to zero. This follows from the mean ergodic theorem: any weak limit of these bounded averages in the GNS representation is central by locality and invariant by the boundary estimate. An invariant central self-adjoint operator must be scalar, since rescaling it to a positive contraction and conditioning the vector state by it and its complement gives an invariant decomposition. Extremality and cyclicity then force scalar action. The mean ergodic theorem gives strong convergence on the cyclic vector to this scalar times the vector.

Fix $m$ and a compact set $C$ of $m$-cube states with $\max_C K<R V_m$. Take a small closed neighborhood $U$ still satisfying this strict inequality. We need two forms of local control. The first is for a specified $\theta\in C$ when $A_n(F)$ concentrates at $\Tr F\theta$. One can use the same construction simultaneously for every $\theta\in C$ by covering $C$ by finitely many closed small balls whose slightly enlarged balls are in $U$, and taking unions. The second form is for a convex $C$ when, for every fixed $F$ and $g>0$,
\begin{equation}\label{eq:local}
 \Pr_\tau\{A_n(F)\ge\max_{\theta\in C}\Tr F\theta+g\}
 \le e^{-cV_n}
\end{equation}
uniformly in a family of states $\tau$. For the first form replace the right side by $o(1)$ and take one of the balls. By separation and compactness finitely many $F$ with strictly positive gaps distinguish the complement of $U$ from the chosen convex set. We may insist on a gap of $5g$ for one common small $g>0$.

Partition into disjoint supercells of side $B$ much larger than $m$, omitting an outer remainder. Independently in each supercell choose a uniform offset in $\{0,\ldots,m-1\}^D$ and place the complete grid of side-$m$ tiles inside it. Let $T$ denote this choice and $k=k_T$ the total tile count. Then
\[
 k V_m/V_n=1-O_D(m/B+B/n),\qquad
 \left\|\mathbb E_T\frac{V_m}{V_n}\sum_{Q\in T} F_Q-A_n(F)\right\|
 \le O_D(m/B+B/n).
\]
Indeed every fully internal anchor is selected with probability $1/V_m$. The average over offsets is essential, since ergodicity need not hold on the sublattice. Write $W_T=V_m\sum_{Q\in T} F_Q$.

For ordinary convergence take $B=B_n\to\infty$ with $B_n/n\to0$. The expectation of $(W_T/V_n-\mathbb E_T W_T/V_n)^2$ has norm $O_D(B_n^D/V_n)$ by independence of the cells. The bias vanishes, and Chebyshev gives $o(1)$ average tails around $\Tr F\theta$ whenever the full spatial averages concentrate there. For a finite covering by balls use the actual center of concentration $\theta$ in each ball.

For exponential estimates take $B$ fixed sufficiently large. We use a locality estimate. If $H,J$ are sums of bounded-size Hermitian terms with a bounded sum of norms incident to each site, then for small $t\ge0$
\begin{equation}\label{eq:product}
 \|e^{tJ}e^{tH}\|\le
 \exp\{t\lambda_{\max}(J+H)+O(t^2V_n)\}.
\end{equation}
Indeed $e^{tJ}He^{-tJ}-H$ has norm $O(tV_n)$: in the nested commutator series each new term must meet the accumulated support, so the sum at order $l$ before the factorial is bounded by $C V_n C_1^l l!$. Differentiate the product and bound the Hermitian part of its left logarithmic derivative. Constants may depend on the fixed local supports and strengths. In particular if $H=-V_n A_n(F)$, $J=\mathbb E W_T/2$ with the corresponding factor $1/2$ also on $H$, their sum has norm $O((m/B+B/n)V_n)$.

Set $b=\max_C\Tr F\theta$. Independence and disjointness of the supercells give
\[
 \mathbb E e^{t W_T}\preceq
 \exp\{t\,\mathbb E W_T+C_B t^2 V_n I\}.
\]
For a cell $Y$ the block $\mathbb E e^{tY}$ differs from $e^{t\mathbb E Y}$ by $O_B(t^2)I$ in the two-sided order, hence is dominated by $e^{C_B t^2}e^{t\mathbb E Y}$ by the uniform lower spectral bound. Tensoring proves the display without operator monotonicity of $\exp$.
On the low subspace $P=\id_{\{A_n(F)\le b+g\}}$, \eqref{eq:product} implies
\[
 \|P(\mathbb E e^{tW_T})P\|
 \le \exp\{[t(b+g+O_D(m/B+B/n))+O_B(t^2)]V_n\}.
\]
This follows by inserting $e^{-t V_n A_n(F)/2} e^{t V_n A_n(F)/2}$ to the right of $e^{t\mathbb E W_T/2}$. First fix $B$ so the bias including normalization is below $g/3$, then choose $t$ small. Markov's inequality on $P$, followed by \eqref{eq:local} on $I-P$, gives an exponentially small average probability that $k^{-1}\sum F_Q\ge b+3g$. Here and below splitting an input at a projector costs at most a factor two on the sum of the squared norms, also for mixed inputs by purification.

For each tiling take the reduced state on its $k$ tiles and symmetrize. Use the compact-set dictionary of Section 1 for $U$ at rate strictly below $RV_m$. In the frame formula applied to this symmetrized state, rays with marginal in $U$ contribute exponentially little to the missed vector. Partition the other rays by one of the separating tests and apply the synthesis bound following \eqref{eq:frame}. After averaging over tilings the missed squared norm is $o(1)$ or exponentially small, respectively. Restoring the original order amounts to averaging the missed probability over a uniform permutation of the tile list. Add a full basis on the unused sites. Their cost per site is $O_D(m/B+B/n)\log d$, within the strict slack.

There is one list for all inputs obeying the estimates. To see this, let $Y$ be the random complementary projector of the constructed list (tiling and permutation). Draw $M=\lceil e^{\epsilon V_n}\rceil$ samples and take the union. Its complementary projector is bounded by the sample average. Some such average differs from $\mathbb E Y$ by $e^{-\Omega(V_n)}$ in operator norm. Indeed in the expected trace of the $2p$-th power of the centered average, a word containing any singleton index vanishes. At most $p$ indices remain, giving the bound
$d^{V_n}(2p)^{2p}M^{-p}$ by counting partitions and using norm at most one on centered factors. Take $p=V_n$. Choose $\epsilon$ small compared with the remaining rate slack. This proves simultaneous coverage, including exponential accuracy under \eqref{eq:local}.

Apply this construction to the countably many pairs $(m,l)$ with compact set $\{\theta:K(\theta)\le (R-1/l)V_m\}$ and list rate at most $R-1/(2l)$, omitting empty cases. Assign pair number $i$ the budget $2^{-i}e^{RV_n}$ and include its list when it fits. Each fixed pair eventually fits. This proves the direct part of Theorem~\ref{thm:erg} by the infimum formula.

\subsection{Converse with an entropy budget}
Suppose some dictionaries of rate $R$ capture at least $p>0$ along a subsequence of an ergodic source of mean entropy $s$. By the quantum Shannon--McMillan theorem \cite[Theorem 2.1]{smb}, after compression to a typical projector we have subnormalized states $\omega_n$ differing in trace norm from $\xi_n$ by $o(1)$ and satisfying $\|\omega_n\|\le e^{-(s-o(1))V_n}$. Use a diagonal sequence of tolerances. Necessarily $R\ge s$ by dimension. If $R<s+\cG$, choose $m$ with $G(\xi_m)>V_m(R-s)$.

For any state $\zeta$ on the large cube let $\theta_n(\zeta)$ be its average over all complete translates of the $m$-cube. Then
\begin{equation}\label{eq:tilereg}
 G(\zeta)\ge (V_n/V_m)G(\theta_n(\zeta))-o(V_n)
\end{equation}
uniformly. Tile separately at each of the $V_m$ offsets, losing only $O_m(n^{D-1})$ at each boundary by the extension estimate. Apply \eqref{eq:sandwich} to each tiling and use convexity with tile counts as weights. Each possible anchor is counted exactly once. The same proof holds for $L$.

Separate $\xi_m$ from the compact convex slice $\{G\le V_m(R-s+\epsilon)\}$ with small $\epsilon>0$. There are a Hermitian contraction $F$, a real $a$ and $\delta>0$ such that slice expectations are below $a$ and $\Tr F\xi_m>a+3\delta$. For the capture projector $P$ form
\[
 Y=f(A_n(F))P\omega_n P f(A_n(F)).
\]
Here $f$ is a fixed real polynomial on $[-1,1]$ with $0\le f\le1$, at most $\gamma$ below $a+\delta$ and at least $1-\gamma$ above $a+2\delta$, for arbitrarily small fixed $\gamma>0$. Such polynomials follow by uniform approximation and affine rescaling. Since $A_n(F)$ concentrates, $(I-f)\sqrt{\omega_n}$ has Hilbert--Schmidt norm at most $\gamma+o(1)$. Taking the inner product of $fP\sqrt{\omega_n}$ with $\sqrt{\omega_n}$ gives $\Tr Y\ge(p-\gamma-o(1))^2$. Thus $\zeta=Y/\Tr Y$ has $S(\zeta)\ge(s-o(1))V_n$ by its maximum eigenvalue, and its low spectral mass below $a+\delta$ is at most $\gamma^2/\Tr Y$. For sufficiently small $\gamma$ its averaged marginal has expectation above $a$.

On the other hand a fixed-degree polynomial of a sum of local terms expands into polynomially many Pauli strings, each mapping a dictionary into one of the same size. Consequently \eqref{eq:def} at block length one gives $G(\zeta)\le (R-s+o(1))V_n$, contradicting \eqref{eq:tilereg}. This proves the converse. Integrating the two bounds over any ergodic decomposition, by Fatou and its reverse for bounded functions, gives the mixture claim. No exponential mixing assumption was made, so this source theorem asserts no uniform speed of convergence.

\section{A variational principle for the whole spectral space}
Let $H_n$ be the sum of all admissible translates of a fixed finite list of finite-support Hermitian interactions on this lattice, with open or periodic boundaries. For $\xi\in\cT$, the compact convex set of translation-invariant states, write $E(\xi)$ for the sum of their anchored expectations and $E_*=\max_\xi E(\xi)$. The maximum eigenvalue per site converges to $E_*$: restrict an optimizer for one direction, and periodically tile with independent copies of a finite maximizing state, averaging over the offsets, for the other. The boundary cost in norm is $O(V_n/n)$. Put
\[
 C_e=\{\xi\in\cT:E(\xi)\ge e\},\qquad
 I(e)=\min_{C_e}\cL,\qquad J(e)=\max_{C_e}\cK,\qquad
 P_{n,e}=\id_{[e V_n,\infty)}(H_n).
\]
The extrema exist for $e\le E_*$ because $\mathcal L$ is lower semicontinuous and $\mathcal K$ upper semicontinuous. For a subspace with projector $P$ denote by $b(P,R)$ the largest worst-case squared projection on a list, that is
$\sup_{|D|\le e^{R V_n}}\inf_{\psi\in\operatorname{ran}P,\ \|\psi\|=1}\|P_D\psi\|^2$.
Set $b(0,R)=1$.

\begin{theorem}[Band compression]\label{thm:band}
For $R\ge0$, $e\le E_*$ and all large $n$ the following hold with positive constants depending on strict gaps.
\begin{enumerate}
\item If $R<I(e)$, every unit vector $v$ of rank $\le e^{RV_n}$ satisfies $\|P_{n,e}v\|^2\le e^{-cV_n}$.
\item If $R>J(e)$ there is a single dictionary of size $\le e^{RV_n}$ with $\|(I-P_D)P_{n,e}\|\le e^{-cV_n}$.
\item If $e<E_*$ and $R<J(e)$, then $b(P_{n,e},R)\le e^{-cV_n}$.
\end{enumerate}
In particular for every fixed vector error in $(0,1)$ the exact exponential rate of a common list at interior energy is $J(e)$. As $e\uparrow E_*$ the two extrema converge to the respective extrema on the maximizing face. If all optimizers have zero mean entropy and the same $\cL=r_*$, every sequence of nonempty bands with thresholds $e_n\to E_*$ has the following property. Uniformly over unit vectors in these bands, for every $0<\delta<1$,
\[
 V_n^{-1}\log\chi_\delta(\psi)\longrightarrow r_* .
\]
The same rate holds for a shared dictionary, even at the exact finite-volume maximum eigenvalue. Both strict-rate estimates are exponential, and hold on a fixed sufficiently narrow energy-density band for each rate gap. The result for the bottom follows by negating the interaction.
\end{theorem}
Here $\chi_\delta$ minimizes the rank of a vector within Euclidean distance $\delta$ without a normalization requirement. The largest squared overlap with a unit vector on a given line is one minus the squared distance to that line. No assertion is made about a threshold exactly at the rate.

\begin{proof}
\textbf{Individual exclusion.}

If exclusion fails there are unit vectors with probability $p_n=e^{-o(V_n)}$ on a subsequence. Let $A=H_n/V_n$ and choose a constant $M>\sup_n\|A\|+|e|+1$. Apply $((M I+A)/(2M))^{l_n}$ and normalize, where $1+|\log p_n|\ll l_n\ll V_n$ with both ratios tending to zero. For each fixed $\delta>0$ the mass below $e-\delta$ is bounded by $p_n^{-1}((M+e-\delta)/(M+e))^{2l_n}$ for all small $\delta$, hence tends to zero. Every Pauli term has support at most $O(l_n)$, so by the counting bound in Section 1 the rank is at most $e^{(R+o(1))V_n}$. Tile with copies of this output and uniformly shift the tiling. The resulting invariant state has $\cL\le R+o(1)$: in a large box count intersecting tiles, use the pure list in each, discard outside sites and take the convex combination. Its energy density is at least $e-o(1)$: for every fixed $\delta>0$, the spectral-filter estimate makes the probability below $e-\delta$ tend to zero, the score per site is uniformly bounded, and the tiling omits only a boundary-density error. A limit point contradicts lower semicontinuity and the definition of $I$.

\textbf{Common list.}
For $R>J(e)$ choose one large $m$ such that
$\max_{\xi\in C_e} K(\xi_m)/V_m<R$.
Indeed each $\xi$ admits such a cube with strict slack by the infimum formula. The same cube works on a neighborhood. Take a finite cover, then tile a much larger common cube by each of the finitely many sizes using \eqref{eq:sandwich} and the remainder bound. Apply the construction of Section 2 with the compact convex set $C=\{\xi_m:\xi\in C_e\}$.

We verify \eqref{eq:local} for every state supported in $P_{n,e}$. For fixed $F$ write $b=\max_C\Tr F\theta$. There is $\lambda>0$ with
\[
 \max_{\xi\in\cT}\{\lambda(E(\xi)-e)+\Tr F\xi_m-b-g\}<0 .
\]
This follows by strict separation of the compact convex set of pairs of expectations from the quadrant $[e,\infty)\times[b+g,\infty)$. The coefficient on the second coordinate is positive because $C_e$ is nonempty, and a zero first coefficient can be perturbed. By tiling, the finite-volume maximum of the same linear functional remains at most $-c_0$ for large $n$. For $Q=\id_{[b+g,\infty)}(A_n(F))$, insert exponentials at the two ends to get
\[
 \|Q P_{n,e}\|
 \le e^{-tV_n(b+g+\lambda e)}
 \|e^{t V_n A_n(F)}e^{t\lambda H_n}\|
 \le e^{(-c_0 t+O(t^2))V_n}.
\]
The second inequality is \eqref{eq:product}. This gives the required uniform exponential estimate. The list from Section 2 then has exponentially small missed mass for every unit input in the band, proving the operator-norm claim.

\textbf{Converse for a shared list.}
Fix $\xi\in C_e$ with $\cK(\xi)>R$. For $e<E_*$ choose a small fixed fraction $\alpha>0$ with
$(1-\alpha)\cK(\xi)-\alpha\log d>R$.
Tile a large cube with $m$-cubes. On a fraction $1-\alpha$ put $\sigma=\xi_m$ independently and on the remaining fraction put a pure maximizing vector of the open $m$-cube. Fill unused sites with computational zeros. Choose $m$ sufficiently large and then let $n$ grow. For the resulting product $\tau$ the sum $H_0$ of complete internal cube Hamiltonians has mean above $(e+2\epsilon)V_n$, while $\|H_n-H_0\|\le\epsilon V_n/4$, for a fixed $\epsilon>0$ by the strict contribution of the maximizing cubes. Integer rounding is harmless. In fact $\Tr (I-P_{n,e})\tau\le e^{-cV_n}$. The lower tail of $H_0$ at $(e+\epsilon)V_n$ is exponentially small by independence. The overlap of the higher subspace of $H_0$ with the lower subspace of $H_n$ is exponentially small by \eqref{eq:product} applied to $-H_n,H_0$ and the same exponential insertion.

For a proposed list contract its vectors against the pure input on all sites outside the $k$ copies of $\sigma$. This gives a subspace on these $k$ blocks contained in a dictionary of size at most $|D|d^{V_n-k V_m}$ by basis expansion of the contraction. The compressed positive effect of $P_D$ is bounded by that span projector. Since $K(\sigma)/V_m\ge\cK(\xi)$ and $kV_m/V_n\to1-\alpha$, Theorem~\ref{thm:K} yields $\Tr P_D\tau\le e^{-c' V_n}$ uniformly. Projecting $\tau$ onto the band and normalizing changes it by exponentially little. At least one pure component in the band then has exponentially small captured mass. This proves part 3.

Finally compactness and the respective semicontinuities give convergence of the extrema along increasing thresholds. Under the endpoint hypotheses \eqref{eq:spatial} gives $I(E_*)=J(E_*)$. Apply parts 1 and 2 at a fixed threshold a little below $E_*$, using inclusion for every subsequent band. The best-line identity gives the rank assertion.
\end{proof}

\textbf{A difference between quantifiers.}
For $H_n=0$, $e<0$, the whole space has common cost $\log d$, and individual minimum cost zero. Thus exchanging maximum and minimum in the two principles would lose an extensive amount.  Theorem~\ref{thm:band} controls the worst input after a single list has been fixed.

\paragraph{A commuting check.}
For one qubit per site and $H_n=\sum_j Z_j$, let $0\le e<1$ and put $q=(1-e)/2$. The band is spanned by the computational strings with at most $q V_n$ ones. Its dimension has exponential rate $h(q)=-q\log q-(1-q)\log(1-q)$, and the corresponding exact dictionary gives the upper bound. A list with span dimension $r$ has mean squared projection at most $r/\dim(\operatorname{ran}P_{n,e})$ on an orthonormal basis of the band, giving the matching lower bound. At $e=1$ the band is the single line of the all-zero product state and the rate is zero. For noncommuting interactions, the common-list proof above takes the operator norm after selecting the union of sampled dictionaries; it does not select a list separately for each band vector.

\section{Scope and relation to previous work}
The use of a single list for a subspace is not new. Bravyi et al.~\cite[Definition 7]{bravyi} define exact stabilizer rank for subspaces, and Tang et al.~\cite[Theorem 1]{tang} construct a common exact list for the symmetric subspace of qubits. Here the subspace is a spectral band of an interacting lattice. The contribution is the matching worst-case approximate rate, including the operator-norm upper bound on the full band and the converse below that rate. The rate is a variational formula, not an assertion of efficient computation. The quantum Shannon--McMillan theorem supplies the entropy term in the source converse, and the coherent frame for symmetric purification is standard. The argument does not assume exponential mixing or a gap. At the finite-volume maximum, the equality of the two asymptotic rates uses the stated maximizing-face hypothesis; it is not claimed unconditionally.

\noindent AI assistance was used.
\end{document}